\documentclass[aps,prl,10pt,twocolumn,superscriptaddress,longbibliography]{revtex4-2}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor}
\definecolor{apsblue}{RGB}{24,58,108}
\usepackage[colorlinks=true,linkcolor=apsblue,citecolor=apsblue,urlcolor=apsblue,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Euler Limit of the Repulsive Lieb-Liniger Gas after Release from a Local Potential},pdfauthor={Jiaxu Wen}}
\newtheorem{theorem}{Theorem}

\newcommand{\dd}{\,d}
\newcommand{\EE}{\mathbb E}
\newcommand{\K}{\mathcal T}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother
\title{Euler Limit of the Repulsive Lieb--Liniger Gas after Release from a Local Potential}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}
\date{Version 1.2.0, 31 December 2026}
\begin{abstract}
Which fluid describes a one-dimensional quantum gas after a local potential is switched off? For the repulsive Lieb--Liniger gas at positive temperature, we derive generalized hydrodynamics for the particle, momentum and energy densities. The initial grand canonical state can have any smooth, compactly supported perturbation of the chemical potential on the observation scale. Scattering defines a coordinate in which rapidities stream freely. Averaging in this coordinate before returning to physical space can change a particle count. We therefore derive transport equations for products of the counts. A bound on jumps of marked Bethe waves controls their currents, and the thermal initial law selects a single profile at every fixed Euler time. The conserved relative entropy excludes a loss of energy at large rapidity. We also establish the thermodynamic limit of all three observables at fixed preparation scale and real time.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\section{Releasing a density pulse}

A density pulse in a one-dimensional Bose gas can excite a continuum of velocities. Generalized hydrodynamics (GHD) assigns a velocity to each Bethe rapidity~\cite{GHD1,GHD2}. In the repulsive gas of Lieb and Liniger~\cite{LL}, rapidities label the momenta of scattering states. Their distribution is accessible in experiments~\cite{Mal}. Microscopic simulations resolve finer structure than the hydrodynamic profile~\cite{Wat}. Even on large scales the difference from a fluid with just three conserved fields depends on temperature and interaction strength~\cite{Dit}.

Can the evolution of the quantum gas itself be shown to give the GHD profile after release? There is a geometric reason to expect it. An overtaking event shifts an outgoing wave packet by a derivative of the scattering phase. Counting such shifts gives a rapidity-dependent distance in which propagation is free~\cite{Geo,Sol}. H\"ubner and Doyon~\cite{HD} used this coordinate to solve the fluid equation. In the quantum problem, Doyon and H\"ubner~\cite{DH} constructed a corresponding ordered count on Bethe waves. Their passage from the microscopic evolution to a factorized equation identifies two further steps: controlling clustering in the evolving state and replacing the ordered expression by averages over fluid cells [Sec.~5.3, following Eq.~(128) of Ref.~\cite{DH}]. Equilibrium space-time correlations~\cite{Corr} probe propagation around a stationary state. Here a finite perturbation changes the velocities during the evolution.

We keep the joint probability law of the macroscopic counts until their evolution selects a unique profile. This avoids assuming clustering after release. In a classical soliton system one can start with simultaneous particle counts~\cite{BB}. Here both the positive law and a bound on its current have to be obtained from quantum observables.

\paragraph{Preparation.}
Set \(\hbar=2m_{\rm atom}=1\). In an \(N\)-particle sector on a ring of circumference \(R\), use the periodic Bose Hamiltonian
\begin{equation}
 H=-\sum_i\partial_i^2+2c\sum_{i<j}\delta(x_i-x_j),\qquad 0<c<\infty .
 \label{eq:H}
\end{equation}
Take \(\beta>0\), \(\nu\in\mathbb R\), and a real profile \(\mu\) with \(\mu-\nu\in C_c^\infty(\mathbb R)\). In the centered interval place the potential \(\nu-\mu(x/\ell)\), extended periodically once the perturbation fits. Prepare the grand canonical state on Bose Fock space and remove the potential at time zero:
\begin{align}
 \Gamma_0&=Z_\mu^{-1}\exp\!\left[-\beta\left(H-\sum_i\mu(x_i/\ell)\right)\right],\nonumber\\
 \Gamma_t&=e^{-itH}\Gamma_0e^{itH} .\label{eq:prep}
\end{align}
For a real spatial test \(g\) write \(n[g],p[g],h[g]\) for particle number, momentum and energy. In a wave function \(\psi\) their forms are
\begin{align}
 n[g]&=\sum_i\int g_i|\psi|^2\dd x,\qquad
 p[g]=\sum_i\operatorname{Im}\int g_i\bar\psi\partial_i\psi\dd x,\nonumber\\
 h[g]&=\sum_i\int g_i|\partial_i\psi|^2\dd x
 +2c\sum_{i<j}\int g_i\delta_{ij}|\psi|^2\dd x ,\label{eq:forms}
\end{align}
where \(g_i=g(x_i)\), \(\delta_{ij}=\delta(x_i-x_j)\) and \(dx\) is configuration measure. We average in \(\Gamma_t\) and extend by linearity to complex tests.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\textbf{Different physical counts at the same mean normal profile.} (a) At a fixed rapidity with \(b(k)>0\), two equally weighted pulses of amplitudes \(a(1\pm\eta)\) (dashed and dotted, \(\eta=1/2\)) have the solid curve as their mean. (b) Excess cumulative count of the mixture relative to inversion of the mean. (c) The corresponding density difference integrates to zero but is locally nonzero. Panels (b) and (c) show the coefficients after division by \(a^2\eta^2\int b(K*b)\) as \(a\to0\). The unit pulse has \(D(X)=[1+\tanh(2X/(1-X^2))]/2\) on \((-1,1)\), extended by 0 and 1 to the left and right, and \(d=D'\). This finite-cloud calculation illustrates the inversion step.}
\label{fig:mix}
\end{figure*}

\paragraph{Thermal initial data.}
Write \(X=x/\ell\), \(\tau=t/\ell\). Convolution is in rapidity against \(dk\), with
\begin{equation}
 K(d)=\frac{2c}{c^2+d^2},\qquad \K g=\frac{K*g}{2\pi} .\label{eq:K}
\end{equation}
At chemical potential \(s\) let \(\lambda_s\) be the Yang--Yang density~\cite{YY}. In our normalization
\begin{align}
 \varepsilon_s&=\beta(k^2-s)-\K\log(1+e^{-\varepsilon_s}),\nonumber\\
 \theta_s&=(1+e^{\varepsilon_s})^{-1},\qquad
 2\pi\lambda_s=\theta_s(1+K*\lambda_s).\label{eq:YY}
\end{align}
Thus \(\theta_s\) is the occupied fraction of available states. On the range of \(\mu\), it has a uniform Gaussian upper bound and a uniform supremum \(q_*<1\).

\begin{theorem}[Thermal release]\label{thm:main}
For every preparation above, every fixed \(\tau\ge0\) and every \(f\in C_c^\infty(\mathbb R)\), put \(f_\ell(x)=f(x/\ell)\). Then
\begin{equation}
\begin{aligned}
 &\lim_{\ell\to\infty}\lim_{R\to\infty}\ell^{-1}
 \langle(n,p,h)[f_\ell]\rangle_{\ell\tau}\\
 &\hspace{9mm}=\int f(X)(1,k,k^2)\rho(X,k,\tau)\dd X\dd k .
\end{aligned}\label{eq:limit}
\end{equation}
The same answer holds along every sequence with \(\ell\to\infty\) and \(R/\ell\to\infty\). The root density \(\rho\) and current \(j=v\rho\) obey
\begin{align}
 \partial_\tau\rho+\partial_X j&=0,\qquad \rho(X,k,0)=\lambda_{\mu(X)}(k),\nonumber\\
 (1+K*\rho)j-\rho(K*j)&=2k\rho .\label{eq:ghd}
\end{align}
The contraction in Eq.~\eqref{eq:contract} specifies the smooth solution at all finite times.
\end{theorem}
The dispersion \(k^2\) gives the bare velocity \(2k\). Equation~\eqref{eq:ghd} adds a shift for each crossing:
\[
 v(k)=2k+\int K(k-q)\rho(q)[v(q)-v(k)]\dd q .
\]
Here both fields are evaluated at \((X,\tau)\). The velocity depends on the entire distribution, while its first three moments give the measured densities. In particular the second moment includes the contact energy in Eq.~\eqref{eq:forms}.

\section{Why transport a law?}\label{sec:mix}

Consider first a finite cloud. Let \(m(y,k)\) denote mass per unit normal distance and rapidity, and \(M(y,k)=\int_{-\infty}^y m(z,k)\dd z\). At a physical cut \(X\) the normal cut \(Y(k)\) and count \(C(X,k)\) are related by~\cite{Geo,HD}
\begin{equation}
 Y=X+K*C,\qquad C(X,k)=M(Y(k),k) .\label{eq:cloud}
\end{equation}
For \(m=a b(k)d(y)\) with smooth nonnegative compact profiles and small \(a\), write \(D(X)=\int_{-\infty}^X d(y)\dd y\). Iterating once gives
\begin{equation}
 \int C\dd k=aD\int b+a^2 Dd\int b(K*b)+O(a^3).
\end{equation}
Mixing the two amplitudes \(a(1\pm\eta)\) with equal weights leaves the mean \(m\) unchanged, even under free streaming. It multiplies the quadratic term in the mean count by \(1+\eta^2\) (Fig.~\ref{fig:mix}). Thus a transport equation for the mean in normal distance can miss part of a measured density.

At finite background density a count from \(-\infty\) diverges. Choose a smooth \(0\le r\le1\) equal to one far left and zero far right. For a phase-space measure \(\rho\) put
\begin{equation}
 Y(X,k)=X+\int K(k-q)(1_{Z<X}-r(Z))\,\rho(dZ\dd q).
 \label{eq:height}
\end{equation}
The subtraction leaves a bounded interval at each \(X\). The reference count fluctuates with the profile; its flux changes the velocity in this coordinate.

\section{The current of a marked wave}

\paragraph{Local bounds.}
Let \(\sigma_R\) be the periodic Gibbs state at \(\nu\). The relative entropy \(D(\Gamma_t\|\sigma_R)\) is constant in time. For a physical interval \(I\) split into cells \(B\) of lengths between one and two, let \(H_I=h[1_I]\) and \(N_B=n[1_B]\). We use
\begin{align}
 D(\Gamma_t\|\sigma_R)&\le C(1+\ell),\nonumber\\
 \Big\langle H_I+\sum_{B\subset I} N_B^2\Big\rangle_t&\le C(1+\ell+|I|).\label{eq:bound}
\end{align}
Repulsion gives a quadratic number cost on a unit interval. To see the scaling, insert Neumann cuts in a cell with \(m\ge4\) particles to make \(\lfloor m/2\rfloor\) equal pieces. At least \(m/4\) disjoint pairs remain in common pieces; kinetic and contact energy cost at least a constant times \(m\) per pair by rescaling the two-body form. Comparing free energies across a cut costs \(O(1)\) independently of the length of the remaining gas (Appendix~\ref{app:surface}). The local Gibbs inequality now gives Eq.~\eqref{eq:bound}. In particular the expected sum of squared counts divided by \(\ell^2\) in a mesh of macroscopic width \(\delta\) on a fixed window is \(O(\delta+\ell^{-1})\).

\paragraph{Keeping a rapidity label.}
On the line in each finite sector put \(\phi(d)=2\arctan(d/c)\), \(\sigma_{ij}=\operatorname{sgn}(x_i-x_j)\), and
\begin{equation}
 E(x,k)=\Big(\prod_{i<j}\sigma_{ij}\Big)
 e^{ix\cdot k+(i/2)\sum_{i<j}\sigma_{ij}\phi(k_i-k_j)} .
 \label{eq:wave}
\end{equation}
With \(U\psi=\int\bar E\psi\dd x\) use \(dk_i/(2\pi)\) per spectral coordinate. On Bose inputs \(U\) is unitary onto antisymmetric functions. A multiplier \(b(k_i)\) on one label can break this symmetry and produce a jump on inversion. On smooth packets define \(J_{ij}F\) as the trace of \(U^*F\) on the side \(x_i>x_j\) minus the opposite trace. It extends to all spectral \(F\) by the bound
\begin{equation}
 \|U^*F\|^2+c^{-1}\sum_{i<j}\|J_{ij}F\|^2\le\|F\|^2 .
 \label{eq:jump}
\end{equation}
The same one-sided Fourier support that resolves the initial condition in the propagator of Tracy and Widom~\cite{TW} makes the adjoints of different jump maps orthogonal. It also limits the range of a marked translation (Appendix~\ref{app:face}). A test of bounded Fourier range thus acts locally on the ring.

For \(X_i=x_i/\ell\), write \(a_i=a(X_i)\), \(b_i=b(k_i)\). The operator representing \(\int a b\dd\rho\) is
\begin{equation}
 \ell^{-1}\sum_i [a_i b_i]=\ell^{-1}\sum_i a_i U^*b_i U .
\end{equation}
For products, expand the sums, putting positions on the output and rapidity factors inside a single transform. Cut off the count divided by \(\ell\) in a larger window at level \(M\). On these sectors moving a smooth position factor through a finite-range operator costs \(O_M(\ell^{-1})\). In a product put the right sum in input order. The intervening projection \(UU^*\) acts as the identity on that antisymmetric sum. Moving the positions back gives multiplication in the limit. The same estimate gives adjunction and, by splitting \(a\) into two square roots, positivity for \(a,b\ge0\). The joint spectral theorem on bounded sectors and Eq.~\eqref{eq:bound} on the discarded sectors give a subsequential law \(P_\tau\) on positive phase-space measures.

A current keeps one label \(i\) open to pair the marked wave with \(\partial_i\psi\) and its jump with the trace of \(\psi\). Let \(G_i=a_i b_i F\), where \(F\) sums over all auxiliary labels. First complete this sum by restoring terms with an index equal to \(i\); a coincidence costs one free sum. Cancel \(UU^*\) on the closed sum \emph{before} moving \(a_i\), since \(a_i\psi\) need not be symmetric. This gives a common spectral vector \(V_i=b_i U a_i[F]\psi\) for the bulk and jump terms [Supplement, Eq.~(4.3a)]. For sums of such coefficients, \(\ell^{-1}\sum_i\|V_i\|^2\) tends after state averaging to \(\EE\int |G|^2\dd\rho\). Equation~\eqref{eq:jump} and Cauchy--Schwarz against the local energy thus give a current functional of the form
\begin{equation}
 \EE\int G\dd j,\quad j=u\rho,\quad
 \EE\int_{I\times\mathbb R} u^2\dd\rho\le C(1+|I|),\label{eq:u}
\end{equation}
for a macroscopic interval \(I\). The time-integrated version gives one \(u(\tau,\rho,X,k)\) for all the products.

\section{The reference flux and the product equation}

For smooth compact \(a\), a rapidly decreasing \(b\) of smooth compact Fourier support and \(d=0,1,\ldots\), define
\begin{align}
 L_{a,b,d}&=\int a(X)b(k)Y(X,k)^d\dd\rho,\nonumber\\
 B(k)&=\int K(k-q) r'(Z)\,j(dZ\dd q).
 \label{eq:L}
\end{align}
Allow \(b=1\) for \(d=0\). For products \(F\) of these coordinates with smooth count cutoffs we obtain, in distributions,
\begin{align}
 \partial_\tau\EE F&=\EE\mathcal D F,\qquad
 \mathcal D(FG)=G\mathcal D F+F\mathcal D G,\nonumber\\
 \mathcal D L_{a,b,d}&=\int a'bY^d\dd j
 +d\int abY^{d-1}(2k-B)\dd\rho .\label{eq:derivation}
\end{align}
A cutoff \(\xi(\int\chi\dd\rho)\) contributes \(\xi'\int\chi'\dd j\). All factors on the right refer to the same measure.

To derive Eq.~\eqref{eq:derivation}, mark a distinct label for each factor and shift its rapidity by an independent \(s_i=z_i/\ell\); all unmarked shifts are zero. In the inverse transform replace \(E\) by
\begin{equation}
 E(x,k+s)\exp\!\left(i\sum_{i\ne j}[\tfrac12-r(X_j)]\Delta_i\phi_{ij}\right),
 \label{eq:shift}
\end{equation}
where \(\Delta_i\phi_{ij}=\phi(k_i+s_i-k_j)-\phi(k_i-k_j)\). A phase derivative in \(z_i\) at zero gives
\begin{equation}
 X_i+\ell^{-1}\sum_{j\ne i}(1_{x_j<x_i}-r(X_j))K(k_i-k_j),
\end{equation}
the empirical version of Eq.~\eqref{eq:height}. Use \((\partial_{z_i}/i)^d\) on the wave for power \(d\). Higher derivatives of one phase have an extra \(1/\ell\) since they involve at most one spectator sum.

Sum over mark assignments with their test factors. At coincidence the smooth amplitude in Eq.~\eqref{eq:shift} is invariant under simultaneous exchange of the rapidities and marks. The paired plane waves then obey the contact condition even when both labels are shifted. Compute \(i\ell[H,\cdot]\) before taking the derivatives at zero. The energy difference \(2k\cdot s+|s|^2\) supplies \(2k\). Derivatives of the amplitude, integrated by parts once, give the bulk and face current of Eq.~\eqref{eq:u}. Differentiating \(a\) gives the spatial flux and differentiating \(-r\) gives \(-B\). Second spatial derivatives vanish in the limit. This calculation works with all the marks present, giving the product rule.

Rounding an ordering indicator over width \(\delta\) costs a squared norm \(O_M(\delta)\) in the limit, by the mesh bound after Eq.~\eqref{eq:bound}. When the coefficient itself jumps on the open face, its other label is fixed by that face. The missing sum leaves a factor \(1/\ell\) and the accompanying \(K\) has a finite transverse \(L^2\) norm. On each bounded Fourier block, approach the face from one side on smooth inputs. The transverse estimate extends this finite-range trace by density. The resulting current error is \(O_M(\ell^{-1/2})\). The Fourier transform of \(K\) decays as \(e^{-c|s|}\); localization of the differentiated formula removes the periodic seam. Sections 2, 4 and 5 of the Supplement give these estimates uniformly in the ring length.

\section{The initial law and the energy budget}

To identify the spectral measure, split space smoothly into periodic cells with transition strips of width \(\sqrt\ell\) at a fixed macroscopic mesh. In each cell measure the commuting Bethe charges. By finite propagation their bounded-range tests agree in the interiors with the marked sums. Equation~\eqref{eq:bound} controls the discarded number and momentum at the edges. The cell spectra obey \(H_{\rm cell}=\sum k_i^2\)~\cite{LL,Dor}, so on fixed windows the tails beyond \(|k|=D\) cost \(O(D^{-2})\) in number and \(O(D^{-1})\) in momentum. This identifies both limits. For energy we obtain at first only
\begin{equation}
 e(dX)\ge \EE\int k^2\rho(dX\dd k),\label{eq:defect}
\end{equation}
where \(e\) is a subsequential limit of the physical energy per macroscopic length. Write \(\rho(dX\dd k)=dX\,\rho_X(dk)\); the spatial marginal has locally square-integrable density by Eq.~\eqref{eq:bound}.

For a rapidity density \(\lambda\), set \(g_\lambda=(1+K*\lambda)/(2\pi)\), \(\theta=\lambda/g_\lambda\) and \(s(x)=-x\log x-(1-x)\log(1-x)\). Write \(p_0(\beta,\nu)\) for log partition function per length. In terms of the Yang--Yang entropy~\cite{YY}, the cost of a fluctuation~\cite{DLP} is
\begin{align}
 I_\nu(\lambda)&=p_0(\beta,\nu)+\int\beta(k^2-\nu)\lambda(k)\dd k-S(\lambda),\nonumber\\
 S(\lambda)&=\int g_\lambda s(\theta)\dd k .\label{eq:rate}
\end{align}
Finite cost requires a density \(0\le\lambda\le g_\lambda\) of finite second moment. It is the integral against \(g_\lambda\) of the binary relative entropy of \(\theta\) with respect to \(\theta_\nu\); its unique zero is \(\lambda_\nu\).

The conserved relative entropy divided by \(\ell\) tends to \(D_*=\int I_\nu(\lambda_{\mu(X)})\dd X\), by bracketing the preparation between constant drives in cells. For any bounded interval \(I\) with endpoints of zero \(e\)-mass and \(0<\alpha<\beta\), we obtain
\begin{equation}
\begin{aligned}
 D_*\ge{}&\EE\int_I I_\nu(\rho_X)\dd X\\
 &+\alpha\left[e(I)-\EE\int_{I\times\mathbb R}k^2\dd\rho\right].
\end{aligned}\label{eq:cost}
\end{equation}
The second term comes from lowering the quadratic coefficient of the reference drive \emph{before} taking the weak limit (Appendix~\ref{app:cost}). At zero time the initial mean number, obtained by differentiating the pressure, makes the integrated difference \(I_\nu-I_{\mu(X)}\) in expectation exactly \(D_*\) on any interval containing the perturbation. Both remaining terms are nonnegative. Thus the initial law is concentrated on the profile in Eq.~\eqref{eq:ghd}.

\section{Streaming selects a single profile}

Use a countable family of cutoff coordinates separating positive measures. Their bounded products have continuous limiting expectations: at a common count cutoff the commutator bounds are uniform in time, and the extra cutoff can be removed uniformly by Eq.~\eqref{eq:bound}. This yields a narrowly continuous law on the product of coordinate intervals, with the specified initial trace. Equation~\eqref{eq:derivation} is its continuity equation. The superposition theorem of Ambrosio and Trevisan~\cite{AT}, Theorem 7.1, gives a law on paths with these marginals, satisfying the coordinate equations almost everywhere in time. Along a path the local count is bounded on bounded time intervals: its smooth truncations have derivatives dominated by \(C\int |\chi'|\dd|j|\), integrable by Eq.~\eqref{eq:u}. This removes the count cutoffs pathwise (Supplement, Sec.~7.1).

At a fixed rapidity, \(\partial_X Y=1+K*\rho_X\ge1\) and \(Y(0,k)\) is bounded on the path. For a compact test of \(Y\), choose \(a=1\) on its possible preimage and approximate the test and its derivative by polynomials on the resulting bounded range. By Eq.~\eqref{eq:derivation}, the image measure \(m=(Y,k)_\#\rho\) obeys
\begin{equation}
 \partial_\tau m+\partial_y[(2k-B)m]=0.
\end{equation}
Define \(\theta_0(Y_0(X,k),k)=\theta_{\mu(X)}(k)\) and put \(W=Y+\int_0^\tau B_s\dd s\). Translation and monotone change of variables give, with \(A=1+K*\rho\),
\begin{equation}
 \rho=\frac{A}{2\pi}\theta_0(W-2k\tau,k).\label{eq:stream}
\end{equation}
For almost every spatial slice \(A\) is bounded since the local mass is finite. Equation~\eqref{eq:stream} improves this to \(\|A\|_\infty\le (1-q_*)^{-1}\) since \(\int K=2\pi\). Hence \(\rho\) has a uniform Gaussian envelope. This is the regularity needed to identify the current.

Indeed \(d=0\) gives continuity and hence \(\partial_\tau Y=-K*j-B\). Subtract \(Y\) times continuity from the \(d=1\) equation:
\begin{equation}
 \rho(-K*j-B)+j A=(2k-B)\rho .
\end{equation}
The reference flux cancels. The product rule follows by mollifying \(Y\) locally in space-time: its first derivatives and \(j\) are locally square integrable by Eq.~\eqref{eq:u} and the bound on \(\rho\). This proves the velocity relation in Eq.~\eqref{eq:ghd} along almost every path.

Now \(\partial_X W=A\) and \(\partial_\tau W=-K*j\). With \(M_0(y,k)=\int_0^y\theta_0(z,k)\dd z/(2\pi)\), the spatial and temporal derivatives of \(M_0(W-2k\tau,k)\) are \(\rho\) and \(-j\), respectively. Hence
\begin{equation}
 W=X+C_0+K*[M_0(W-2k\tau,k)].\label{eq:contract}
\end{equation}
The function \(C_0(k)\) is fixed by substituting \(X=\tau=0\), where \(W=Y_0\). The right-hand side contracts bounded rapidity functions by \(q_*\). The term at \(W=0\) is bounded by the Gaussian envelope. This is the quadrature of Ref.~\cite{HD} with the constant fixed by the initial subtraction. Its unique solution is smooth by differentiation of the contraction. Thus almost all paths agree almost everywhere in time; continuity of the cutoff marginals makes the law a point mass at \emph{each} observation time.

\paragraph{Energy saturation.}
The filling \(2\pi\rho/A\) is advected at \(v\), and \(\partial_\tau A+\partial_X(vA)=0\). The entropy density \(A s(\theta)/(2\pi)\) and \(\beta(k^2-\nu)\rho\) therefore obey continuity equations. For bounded times the filling differs from background only for \(|X|\le C_T+2T|k|\), by Eq.~\eqref{eq:stream} and bounded \(K*j\). The Gaussian envelope and the contraction give integrable background-subtracted densities and fluxes. Consequently \(\int I_\nu(\rho_X)\dd X=D_*\). Exhausting space in Eq.~\eqref{eq:cost} leaves zero mass for the nonnegative defect in Eq.~\eqref{eq:defect}. This proves the joint limit.

\section{Fixed time and nonlinear response}

The iterated limit also requires convergence with \(\ell\) fixed. Appendix~\ref{app:inner} explains how empty spatial cuts in the imaginary-time trace determine the thermodynamic limit of bounded insertions and how a decomposition of the preparation transfers energy integrability to real time. Given that inner limit, choose along any sequence \(\ell\to\infty\) ring lengths \(R>\ell^2\) approximating the normalized readings to \(o(1)\). The joint result proves Eq.~\eqref{eq:limit}.

\paragraph{Two pulses.} Take \(\mu=\nu+a_1u_1+a_2u_2\) with disjoint compact supports for the two smooth perturbations. The physical foot \(Z_k\) of a characteristic ending at \((X,k,\tau)\) solves
\begin{equation}
 Z_k=X-2k\tau-\int K(k-q)\int_{Z_q}^{Z_k}\lambda_{\mu(s)}(q)\dd s\dd q .\label{eq:foot}
\end{equation}
This follows by subtracting the initial form of Eq.~\eqref{eq:contract} at \(Z_k\). Take the difference of the two-pulse reading and the two single-pulse readings, adding back the background. Expand the \emph{limit} of this combination. Put \(z_k=X-v_\nu(k)\tau\), and write \(Z_i,Z_{12}\) for the two first derivatives and the mixed derivative of the foot at zero amplitudes. At a fixed position the initial mixed derivative vanishes. For the count from a fixed initial point to the moving foot, the mixed coefficient is
\begin{equation}
 C_{12}=\lambda_\nu Z_{12}+\partial_\nu\lambda_\nu
 \left[u_1(z_k)Z_2+u_2(z_k)Z_1\right].\label{eq:mixed}
\end{equation}
The mixed coefficients for the weak momentum and the local Euler momentum flux are, respectively,
\begin{align}
 P_{12}[f]&=-\int f'(X)k C_{12}\dd X\dd k,\nonumber\\
 \Pi_{12}(X,\tau)&=-\partial_\tau\int k C_{12}\dd k .
\end{align}
The continuity equation fixes only the spatial derivative of the flux. We fix the full flux at infinity to its uniform background value, so the mixed background vanishes. Section 9 of the Supplement gives the linear integral equations for the derivatives. The endpoint terms in Eq.~\eqref{eq:mixed} retain the rapidity dependence of the shifts even though the integrated particle current equals twice the momentum density.

The result concerns smooth spatial averages at fixed Euler times after the potential is removed. Its two thermal inputs play distinct roles: a filling strictly below one makes the inverse map contractive, while the relative entropy of the preparation fixes the second moment of the physical gas.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820415/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820415}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}
\section*{End Matter}
\appendix
\setcounter{secnumdepth}{1}
\section{Uniform surface cost}\label{app:surface}

For boundary condition \(B\) write \(s_B(L)=\log Z_B(L)\) in the homogeneous gas. Dirichlet concatenation and Neumann cutting bracket the periodic bulk pressure between \(p_D=\sup_{L\ge1}s_D(L)/L\) and \(\inf_{L\ge1}s_N(L)/L\). Set \(u(L)=s_N(L)-p_D L\). Split a Neumann Gibbs state smoothly into a Dirichlet copy of the interval and two Neumann end strips of length two. Real weights with \(\sum w_i^2=1\) induce an isometry on Fock space. Localization adds at most \(C\langle N_{\rm ends}\rangle\) in kinetic energy; the contact term decreases since \(\sum w_i^4\le1\). Subadditivity of entropy and the Gibbs variational formula give
\begin{align}
 u(L)&\le C+C\langle N_{\rm ends}\rangle,\nonumber\\
 u(L)&\le u(L-4)+C-a\langle N_{\rm ends}^2\rangle .
\end{align}
The second inequality follows by a sharp Neumann cut in the same state, retaining half the end energy. At a new maximum along a progression of step four it bounds the end moment, so the first bounds the maximum uniformly. The pressures coincide. Now \(u\ge0\), hence the end moment is bounded at all lengths and the smooth split also bounds \(s_D\) from below. Thus \(s_B(L)=p_0 L+O(1)\) for all three boundary conditions. Cutting a general state therefore costs at most a constant per interface in the sum of marginal relative entropies. Reserving half the local energy in this bound and absorbing the linear potential by the quadratic number cost yields Eq.~\eqref{eq:bound} (Supplement, Sec.~3).

\section{Bulk and face orthogonality}\label{app:face}

For a pair ordered oppositely at output \(x\) and input \(y\), direct the inversion from the larger output coordinate \(i\) to the smaller one \(j\). The factor in the kernel of \(U^*e^{-ia\cdot k}U\) is, for \(d=k_i-k_j\),
\begin{equation}
 S(d)=\frac{d-ic}{d+ic}=1-2c\int_0^\infty e^{-cu+i d u}\dd u .
\end{equation}
Thus \(D=x-y=a-\sum_{i\to j}u_{ij}(e_i-e_j)\) with \(u_{ij}\ge0\). On each edge \(D_i\ge D_j\), so \(|D|\le |a|\). At zero translation distinct chambers are orthogonal and the equal chamber gives the identity. At nonzero translation a moving unmarked label with positive displacement has an incoming edge; tracing it back ends at a marked label whose swept interval contains its own. For negative displacement reverse the argument. Spectators beyond these intervals act by the identity.

Against a coincidence face the corresponding difference inserts \(S-1\) with the same support. For distinct faces the support at zero translation would require identical configurations on two different relatively open faces. The same argument separates a face from the bulk. On the same face at fixed total momentum the transverse integral is
\begin{equation}
 \int |S(d)-1|^2\frac{\dd d}{4\pi}=c .
\end{equation}
Treat the pair as a block of weight two in the displacement inequality for all spectator inversions. This gives mutually orthogonal isometries \(U\) and \(c^{-1/2}J_{ij}^*\), proving Eq.~\eqref{eq:jump}. On antisymmetric packets the inverse satisfies the contact condition. At large positive time stationary phase on each chamber selects the corresponding velocity ordering. Their squared norms sum to the spectral norm. Conservation then gives unitarity on the physical subspace (Supplement, Sec.~2).

\section{Charging the energy defect}\label{app:cost}

In length \(L\) a Bethe eigenstate with \(\lambda=L^{-1}\sum_i\delta_{k_i}\) occupies distinct quantum numbers \(I_i\in\mathbb Z+(N-1)/2\)~\cite{Dor,Die,Ems},
\begin{equation}
 \frac{I_i}{L}=h_\lambda(k_i),\qquad
 h_\lambda(k)=\frac{k+\int\phi(k-q)\dd\lambda(q)}{2\pi}.
\end{equation}
The lattice of slots in \(I/L\) has density \(L\), and \(h_\lambda'=g_\lambda\). Binomial counting in these slots gives \(S(\lambda)\) per length. The bounded shift \(|h_\lambda-k/(2\pi)|\le N/(2L)\) controls the slot tails on energy sublevels. Monotonicity of \(\phi\) gives uniqueness of the inverse slot map by coupling equal slots and taking the scalar product with the difference of their rapidities. The Supplement, Sec.~6.1, gives both counting bounds for drives \(w=a k^2+O(1)\), \(a>0\).

Dephase a periodic cell in its Bethe basis. For the reference drive \(w=\beta(k^2-\nu)\), denote the resulting relative entropy by \(D_w\). Set \(w'=w-\alpha k^2\). Exactly,
\begin{equation}
 D_w=D_{w'}+\alpha\langle H_{\rm cell}\rangle+\log(Z_w/Z_{w'}).
\end{equation}
Coarse graining the empirical rapidities and applying the closed-set counting bound to each probability bounds \(\liminf D_{w'}/L\) from below by the expected rate at \(w'\). Restoring \(w\) subtracts \(\alpha\) times the limiting spectral second moment while adding \(\alpha\) times the prelimit physical energy per length. Summing cells and refining the mesh gives Eq.~\eqref{eq:cost}: smooth splitting costs \(o(\ell)\) at fixed mesh, and cell endpoints can avoid all atoms of \(e\).

\section{The thermodynamic limit at fixed time}\label{app:inner}

At fixed \(\ell\) the perturbation \(V=\sum_i(\mu(x_i/\ell)-\nu)\) is localized. The homogeneous imaginary-time heat trace is a positive sum over Brownian bridges with permuted endpoints~\cite{Feyn} and a penalty for contact local time. A point missed by every bridge cuts the trace into Dirichlet intervals. To localize a bounded insertion one needs such cuts on both sides, even at positive chemical potential.

Here are the steps of the proof in Sec.~8 of the Supplement. A twist through angle \(\eta\) at a cut changes the Hamiltonian in a uniform gauge by \(\pm2\eta P_{\rm tot}/R+\eta^2 N/R^2\). Positivity and the variational inequality squeeze the partition ratio to one. Thus configurations of nonzero winding have vanishing weight. Except on a set of arbitrarily small weight, the bridges hitting a candidate cut have bounded diameter and number, with endpoints separated from the cut. Zero winding permits reconnection separately on the two sides. The killed heat kernels and Jensen's inequality for the contact penalty bound the new integrated weight below by a fixed fraction of the old one. Summing over widely separated candidates with exactly one recreated empty cut shows that the probability of finding no cut tends to zero. The argument also covers a local fixed-sector insertion with positive product kernel.

Splitting at the first empty grid point gives a renewal relation for \(e^{-p_0 L}Z_D(L)\). The surface bound and this relation give convergence of the ratios at integer shifts in \(L\), including real circumferences. Inclusion--exclusion then yields convergence for local imaginary-time insertions. Truncate \(V\) in value and expand the prepared state by Duhamel's formula. For interior insertion times the real-time observable can be continued into a strip; Schatten H\"older bounds and uniqueness of the analytic limit transfer convergence from imaginary to real time. The number-square bound removes the truncation.

For local energy, lower the inverse temperature of the homogeneous reference at fixed \(\nu\). The defect between the mean Neumann energy on an interval and that in the limiting reduced state is bounded independently of length. Translation invariance and additivity under sharp restriction make this defect additive, hence zero. This gives uniform integrability in equilibrium.

To transfer it, write \(X=\sqrt{\Gamma_0}\) in the eigenbases of \(\sigma_R\) on the left and \(\Gamma_0\) on the right and put \(d_{ij}=\log(\Gamma_0)_j-\log(\sigma_R)_i\). Then
\begin{equation}
 \sum_{ij}|X_{ij}|^2d_{ij}^2=\| (\beta V+\mathrm{const.})X\|_2^2\le C_\ell .
\end{equation}
In smooth dyadic bands \(D\le |d|\le4D\), \(p_D=\|X_D\|_2^2\le C_\ell D^{-2}\). Fourier representation of the band multiplier times \(e^{d/2}\) gives \(X_D X_D^*\le C e^{CD}\sigma_R\), preserved by time evolution. Each fixed band thus inherits equilibrium integrability. The entropy bound for a normalized band bounds its unnormalized local energy by \(C_I p_D(1+D+|\log p_D|)\). The square roots are summable over dyadic \(D\), so the triangle inequality gives integrability for the evolved preparation. Spectral cutoff now gives convergence of all three forms in Eq.~\eqref{eq:forms}.

\bibliography{assets/References}

@article{LL,
  author = {E. H. Lieb and W. Liniger},
  title = {{Exact analysis of an interacting Bose gas. I. The general solution and the ground state}},
  journal = {Phys. Rev.},
  volume = {130},
  number = {4},
  year = {1963},
  pages = {1605--1616},
  doi = {10.1103/PhysRev.130.1605}
}

@article{YY,
  author = {C. N. Yang and C. P. Yang},
  title = {{Thermodynamics of a one-dimensional system of bosons with repulsive delta-function interaction}},
  journal = {J. Math. Phys.},
  volume = {10},
  number = {7},
  year = {1969},
  pages = {1115--1122},
  doi = {10.1063/1.1664947}
}

@article{GHD1,
  author = {O. A. Castro-Alvaredo and B. Doyon and T. Yoshimura},
  title = {{Emergent hydrodynamics in integrable quantum systems out of equilibrium}},
  journal = {Phys. Rev. X},
  volume = {6},
  number = {4},
  year = {2016},
  pages = {041065},
  doi = {10.1103/PhysRevX.6.041065}
}

@article{GHD2,
  author = {B. Bertini and M. Collura and {De Nardis}, J. and M. Fagotti},
  title = {{Transport in out-of-equilibrium XXZ chains: Exact profiles of charges and currents}},
  journal = {Phys. Rev. Lett.},
  volume = {117},
  number = {20},
  year = {2016},
  pages = {207201},
  doi = {10.1103/PhysRevLett.117.207201}
}

@article{Geo,
  author = {B. Doyon and H. Spohn and T. Yoshimura},
  title = {{A geometric viewpoint on generalized hydrodynamics}},
  journal = {Nucl. Phys. B},
  volume = {926},
  year = {2018},
  pages = {570--583},
  doi = {10.1016/j.nuclphysb.2017.12.002}
}

@article{Sol,
  author = {B. Doyon and T. Yoshimura and J.-S. Caux},
  title = {{Soliton gases and generalized hydrodynamics}},
  journal = {Phys. Rev. Lett.},
  volume = {120},
  number = {4},
  year = {2018},
  pages = {045301},
  doi = {10.1103/PhysRevLett.120.045301}
}

@article{Mal,
  author = {N. Malvania and Y. Zhang and Y. Le and J. Dubail and M. Rigol and D. S. Weiss},
  title = {{Generalized hydrodynamics in strongly interacting 1D Bose gases}},
  journal = {Science},
  volume = {373},
  number = {6559},
  year = {2021},
  pages = {1129--1133},
  doi = {10.1126/science.abf0147}
}

@article{Wat,
  author = {R. S. Watson and S. A. Simmons and K. V. Kheruntsyan},
  title = {{Benchmarks of generalized hydrodynamics for one-dimensional Bose gases}},
  journal = {Phys. Rev. Res.},
  volume = {5},
  number = {2},
  year = {2023},
  pages = {L022024},
  doi = {10.1103/PhysRevResearch.5.L022024}
}

@article{BB,
  author = {D. A. Croydon and M. Sasada},
  title = {{Generalized hydrodynamic limit for the box--ball system}},
  journal = {Commun. Math. Phys.},
  volume = {383},
  number = {1},
  year = {2021},
  pages = {427--463},
  doi = {10.1007/s00220-020-03914-x}
}

@article{HD,
  author = {F. H{\"u}bner and B. Doyon},
  title = {{Quadrature for the generalized hydrodynamics equation and absence of shocks in the Lieb--Liniger model}},
  journal = {Phys. Rev. B},
  volume = {112},
  number = {24},
  year = {2025},
  pages = {L241101},
  doi = {10.1103/5w4p-bxnt}
}

@article{DH,
  author = {B. Doyon and F. H{\"u}bner},
  title = {{Towards an \emph{ab initio} derivation of generalized hydrodynamics from a gas of interacting wave packets}},
  journal = {J. Stat. Mech.},
  volume = {2026},
  number = {4},
  year = {2026},
  pages = {043103},
  doi = {10.1088/1742-5468/ae5c8b}
}

@article{TW,
  author = {C. A. Tracy and H. Widom},
  title = {{The dynamics of the one-dimensional delta-function Bose gas}},
  journal = {J. Phys. A: Math. Theor.},
  volume = {41},
  number = {48},
  year = {2008},
  pages = {485204},
  doi = {10.1088/1751-8113/41/48/485204}
}

@article{Dor,
  author = {T. C. Dorlas},
  title = {{Orthogonality and completeness of the Bethe Ansatz eigenstates of the nonlinear Schr{\"o}dinger model}},
  journal = {Commun. Math. Phys.},
  volume = {154},
  number = {2},
  year = {1993},
  pages = {347--376},
  doi = {10.1007/BF02097001}
}

@article{Die,
  author = {J. F. van Diejen},
  title = {{Diagonalization of an integrable discretization of the repulsive delta Bose gas on the circle}},
  journal = {Commun. Math. Phys.},
  volume = {267},
  number = {2},
  year = {2006},
  pages = {451--476},
  doi = {10.1007/s00220-006-0076-3}
}

@article{Ems,
  author = {E. Emsiz},
  title = {{Completeness of the Bethe Ansatz on Weyl alcoves}},
  journal = {Lett. Math. Phys.},
  volume = {91},
  number = {1},
  year = {2010},
  pages = {61--70},
  doi = {10.1007/s11005-009-0359-7}
}

@article{DLP,
  author = {T. C. Dorlas and J. T. Lewis and J. V. Pul{\'e}},
  title = {{The Yang--Yang thermodynamic formalism and large deviations}},
  journal = {Commun. Math. Phys.},
  volume = {124},
  number = {3},
  year = {1989},
  pages = {365--402},
  doi = {10.1007/BF01219656}
}

@article{AT,
  author = {L. Ambrosio and D. Trevisan},
  title = {{Well-posedness of Lagrangian flows and continuity equations in metric measure spaces}},
  journal = {Anal. PDE},
  volume = {7},
  number = {5},
  year = {2014},
  pages = {1179--1234},
  doi = {10.2140/apde.2014.7.1179}
}

@article{Feyn,
  author = {D. Ueltschi},
  title = {{Feynman cycles in the Bose gas}},
  journal = {J. Math. Phys.},
  volume = {47},
  number = {12},
  year = {2006},
  pages = {123303},
  doi = {10.1063/1.2383008}
}

@misc{Corr,
  author = {F. G{\"o}hmann and K. K. Kozlowski and M. D. Minin},
  title = {{Correlation functions of the Lieb--Liniger Bose gas in equilibrium states: A microscopic approach to space-time asymptotics}},
  year = {2026},
  doi = {10.48550/arXiv.2611.18316},
  eprint = {2611.18316v1},
  archivePrefix = {arXiv}
}

@misc{Dit,
  author = {C. Dittrich and R. S. Watson and E. Laird and K. V. Kheruntsyan},
  title = {{When can the evolution of a finite-temperature Lieb--Liniger gas be approximated by Euler hydrodynamics?}},
  year = {2026},
  doi = {10.48550/arXiv.2612.15970},
  eprint = {2612.15970v1},
  archivePrefix = {arXiv}
}

@misc{TorchbearerWen2026,
 author = {Wen, Jiaxu and Liu, Mingzhe and Duan, Chang-Kui},
 howpublished = {\emph{Autonomous theoretical research with persistent memory and blinded verification}, Zenodo, v1.1.0, \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333}},
 year = {2026}
}
\end{document}